\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{mathptmx,amssymb}}
\usepackage[hmargin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=21pt,footskip=30pt]{geometry}
\usepackage{microtype,enumitem,needspace,etoolbox,fancyhdr,xcolor}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{193B54}
\definecolor{links}{HTML}{125C78}
\hypersetup{colorlinks=true,allcolors=links,
 pdftitle={Uniform rigidity along Bohr-dense sets and weak scattering},
 pdfauthor={Zhuowen Guo (submitting contributor)},
 pdfsubject={100\% AI-generated preprint. Topological dynamics.},
 pdfkeywords={Bohr density, uniform rigidity, weak scattering, minimal systems}}
\newcommand{\result}[2]{#1~\ref{#2}}
\newcommand{\Thm}[1]{\result{Theorem}{#1}}
\newcommand{\Lem}[1]{\result{Lemma}{#1}}
\newcommand{\Cor}[1]{\result{Corollary}{#1}}
\newcommand{\Prop}[1]{\result{Proposition}{#1}}
\newcommand{\Sec}[1]{\result{Section}{#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[2]{\href{https://hexagonmath.org/abs/#1}{\emph{#2}}}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\BeforeBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\BeforeBeginEnvironment{prop}{\Needspace{4\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\BeforeBeginEnvironment{proof}{\Needspace{3\baselineskip}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathrm{id}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cl}[1]{\overline{#1}}
\DeclareMathOperator{\Homeo}{Homeo}

\DeclareMathOperator{\supp}{supp}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.3em,itemsep=1pt,topsep=3pt}
\title{Uniform rigidity along Bohr-dense sets\\and weak scattering}
\author{\href{https://orcid.org/0009-0009-4915-2279}{\textcolor{black}{Zhuowen Guo}} \textit{(submitting contributor)}}
\date{16 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}\setlength{\baselineskip}{25pt}\@title\par}
  \vskip 11pt
  {\normalsize\@author\par}
  \vskip 5pt
  {\small\color{ink}100\% AI-generated by OpenAI Codex\quad\textperiodcentered\quad
   Preprint\quad\textperiodcentered\quad\@date\par}
  \endgroup\vspace{4pt}}
\makeatother
\renewenvironment{abstract}{%
  \small\begin{center}\bfseries Abstract\end{center}\vspace{-3pt}%
  \begin{list}{}{\setlength{\leftmargin}{2.5em}\setlength{\rightmargin}{2.5em}%
    \setlength{\listparindent}{1.5em}\setlength{\itemindent}{1.5em}\setlength{\topsep}{0pt}}\item[]}{\end{list}\par}
\begin{document}
\maketitle

\begin{abstract}
We prove that every Bohr-dense set of integers contains a Bohr-dense subset along which the powers of an infinite minimal weakly mixing system converge uniformly to the identity. Thus a set of times can give a dense orbit for every point of every minimal rotation and a nowhere dense orbit for every point of another minimal system. This answers a question of Richter. The sequence of uniform displacements generates a weakly scattering system whose product with the minimal system is not transitive. The construction uses a first moment identity for the discrete Fourier transform and interpolation using the marker property.
\end{abstract}

\section{Introduction}

Rotate a circle by an irrational angle and observe a point at times in a set $R$ of positive integers. Suppose the observed points are dense. Suppose this holds for every minimal rotation on every compact abelian group. If we replace the rotation by a minimal homeomorphism, must at least one point still have a dense orbit along $R$? This is Richter's question \cite[\S4.4, Question 3]{GQXY}.

Write $\T=\R/\Z$, $e(t)=\exp(2\pi\ii t)$ and $\N=\{1,2,\ldots\}$. Use $\|t\|_{\T}$ for distance to zero and $\|\cdot\|_\infty$ for the maximum of the coordinate distances on $\T^d$. A set $A\subset\Z$ is \emph{Bohr dense} if
\[
 \inf_{a\in A}\|(a-m)\beta\|_\infty=0
 \qquad(d\ge1,\ \beta\in\T^d,\ m\in\Z).
\]
For example, taking $\beta=1/b$ shows that $A$ must meet every residue class modulo $b$. The positive integers are Bohr dense. Indeed, compactness gives arbitrarily large positive $n$ with $n\beta$ arbitrarily close to zero, by taking differences of two close multiples. Then $(m+n)\beta$ approximates $m\beta$.

Bohr density is exactly the condition on rotations above. In one direction use the rotation by $\beta$ on $\cl{\Z\beta}$. In the other use the fact that finitely many characters specify a basic neighborhood in a compact abelian group. Removing finitely many integers preserves Bohr density. Indeed, append an irrational coordinate to $\beta$. The enlarged orbit closure is an infinite compact group and has no isolated points. Delete the finitely many points there and project back.

We work with homeomorphisms $S$ of nonempty compact metric spaces $Y$. The system $(Y,S)$ is minimal if every orbit is dense. It is topologically weakly mixing if $S\times S$ is transitive. Write
\[
                    \Delta(n)=\max_{y\in Y} d_Y(S^ny,y).
\]
We say that $S$ is \emph{uniformly rigid along} $R$ if $\Delta(r)\to0$ as $|r|\to\infty$ in $R$.

\begin{theorem}\label{thm:main}
Every Bohr-dense $A\subset\Z$ contains a Bohr-dense set $R$ along which some infinite minimal system $(Y,S)$ is uniformly rigid. The system is topologically weakly mixing and every ergodic invariant probability on it is weakly mixing.
\end{theorem}

Take $A=\N$. For every $y\in Y$ we have
\[
             \cl{\{S^ry:r\in R\}}=\{S^ry:r\in R\}\cup\{y\}.
\]
This countable closed set has empty interior by Baire's theorem, since an infinite minimal system has no isolated points. Thus the answer to Richter's question is negative.

\Needspace{13\baselineskip}
\subsection{A product which is not transitive}\label{sec:end}
A system is transitive if some positive iterate of each nonempty open set meets any other prescribed nonempty open set. Two systems are weakly disjoint if their product is transitive. A system is \emph{scattering} if it is weakly disjoint from every minimal system, and \emph{weakly scattering} if this holds for every minimal equicontinuous system \cite{BHM,HY02,HY12}. The latter systems are precisely the minimal rotations up to conjugacy. Guo, Qiu, Xu and Ye \cite[Theorem 4.9]{GQXY} showed that separating these two properties would answer Richter's question negatively. The same construction gives both conclusions.

\begin{corollary}\label{thm:product}
There is a weakly scattering system $(X,L)$ whose product with an infinite minimal weakly mixing system $(Y,S)$ is not transitive. One can take $X$ to be the shift orbit closure of the sequence $x(i)=\Delta(i)$ of uniform displacements of $S$.
\end{corollary}
\begin{proof}
Use \Thm{thm:main} with $A=\N$ and let $L$ be the left shift. We use the distance construction of Akin and Glasner \cite[Theorem 4.7]{AG}. Surjectivity and the triangle inequality give
\[
 \Delta(-n)=\Delta(n),\qquad \Delta(m+n)\le\Delta(m)+\Delta(n),
 \qquad |x(i+n)-x(i)|\le\Delta(n).
\]
In particular $L^r x\to x$ along $R$. Given nonempty open $U,V\subset X$, take $L^i x\in U$ and $L^j x\in V$. Then $L^{r+j-i}U$ meets $V$ for all sufficiently large $r\in R$. These times are Bohr dense. The orbit of each point of a minimal rotation is dense along these times. Testing open rectangles gives weak scattering.

Choose nonempty open $V_0,V_1\subset Y$ at distance greater than $a>0$. Put $U=\{u\in X:u(0)<a/2\}$. If $U\cap L^{-n}U$ is nonempty, it contains some $L^k x$, whence
\[
             \Delta(n)\le\Delta(k)+\Delta(k+n)<a .
\]
Thus no iterate of $U\times V_0$ meets $U\times V_1$.
\end{proof}

Why use a weakly mixing partner? A self-joining of a system $Z$ is a closed invariant subset of $Z^2$ projecting onto both factors. For a minimal PI system $Z$, every self-joining projecting onto the square of its maximal equicontinuous factor is all of $Z^2$ \cite[Theorem 6.2]{XY}. For any Bohr-dense set of positive times, the closure of the union of the graphs of the corresponding powers is such a joining. Thus these times carry some point of any given open set into any other. The hitting times between two nonempty open sets of a weakly scattering system are Bohr dense, by testing the product with rotations on $\cl{\Z\beta}$ and taking arbitrarily small open sets about $0$ and $m\beta$. This proves weak disjointness from every minimal PI system, as in \cite[Lemma 4.2]{HSXY}.

\subsection{Glasner's question}
Glasner \cite[Problem 11.4]{Gla04} asked for a monothetic Polish group with no nontrivial continuous circle character and a continuous action on a nonempty compact space without a common fixed point. Following \cite{Gla98}, take the closure of the powers of $S$ in $\Homeo(Y)$ with uniform convergence of maps and inverses. This is a closed subgroup of a Polish group, generated topologically by $S$. Its action on $Y$ has no common fixed point. If $\chi$ is a continuous character, then $r\chi(S)\to0$ along $R$. Every tail is Bohr dense, so $\chi(S)=0$.

While preparing this manuscript for submission, we learned of
Farhangi's Lean formalization of a solution to Glasner's question,
posted on GitHub \cite{FarhangiGlasner}.\footnote{We obtained our
counterexample independently on the afternoon of 16 December 2026
(Beijing time), before becoming aware of Farhangi's work.}
The two proofs use different finite constructions. Farhangi's proof
uses a finite sphere construction from the revised nil-Bohr argument.
Here we instead use Fourier estimates on finite-dimensional normed
tori and pass to a dynamical system by marker interpolation.

\subsection{Related work}
Glasner and Maon \cite[Proposition 6.5]{GM} constructed minimal weakly mixing uniformly rigid systems. Their chosen times return a fixed irrational rotation to the identity, which precludes Bohr density. Griesmer \cite[Theorem 2.1]{Gri} and Badea, Grivaux and Matheron \cite[Corollary 5.3]{BGM} obtained Bohr-dense rigidity sequences in measurable dynamics. The model theorem of Donoso and Shao \cite[Theorem 1.1]{DS} gives uniform rigidity along a subsequence. Passage to a subsequence can lose Bohr density, for instance by retaining only the even terms.

A set of nonzero integers is \emph{Bohr recurrent} if it passes the rotation tests with $m=0$. Katznelson \cite{Kat} asked whether every such set contains a difference of two integers of the same color in every finite coloring. The preprints \cite{K1,K2}, submitted by R.~Alweiss, give counterexamples with $2304$ and four colors, respectively. Our first approach used the finite rotation and sphere constructions of \cite{K2}. We retain the idea of treating large and small sums separately and interpolating one coordinate last.

In their draft of 14 December 2026, Jian Li and Jie Li \cite[Theorems A and B]{LiLi} combine periodic $24$-colorings to obtain a Bohr recurrent set admitting a $48$-coloring. In their draft of 15 December 2026, Jian Li, Jie Li and Hui Xu \cite[Proposition 2.4 and Theorem D]{LiLiXu} obtain $25$ colors for every sufficiently large period and construct common Bohr recurrent times of non-return for a minimal distal system and a minimal weakly mixing system.

Three arguments are related to the second draft. The first moment in \Lem{lem:energy} is the negative average over rows of the moment in \cite[Lemmas A.3 and A.4]{LiLiXu}. The weights in \Sec{sec:torus} correspond to the blocks taken in increasing order in \cite[Lemma B.3, Case 2]{LiLiXu}, and \Lem{lem:openfour} uses the separation argument of \cite[Lemma A.1]{LiLiXu}. We give these arguments in full. No proof in this paper assumes a result from either draft.

\subsection{Outline of the construction}
At each stage we choose finitely many times in $A$. They must approximate a prescribed list of translates in every rotation of a given dimension. At the same time a continuous map must change very little at those times and move a definite distance at time one. We first show how to combine the stages by composing maps on a single space. We then find the times by sampling a map on a normed torus. The number of independent character relations is bounded by the number of rotations tested, however large the torus is.

The main calculation involves a polynomial $F_z$ indexed by an array of phases $z$ and a translation $D$ of finite order. A first moment $H$ satisfies
\[
                        H(Dz)-H(z)=1-\norm{F_z}_2^2 .
\]
Where $F_z$ is large we normalize it. Where it is small, $H$ advances by almost one. We use this increment to cancel a translation when we interpolate between successive arrays.

\smallskip\noindent\textbf{Authorship and review.}
The original proof and manuscript were 100\% AI-generated by OpenAI Codex, which also prepared this revision. Zhuowen Guo is the submitting contributor. Human input included the questions, research notes, references, the proposal to seek a minimal weakly mixing partner and the account of when the result was obtained. The proof awaits independent human review.

\section{From finite sets of times to one system}\label{sec:reduction}

For a finite set $F_j$ consider the condition
\begin{equation}\label{eq:tests}
 \min_{f\in F_j}\|(f-m)\beta\|_\infty<1/j
       \qquad (\beta\in\T^j,\ m\in\Z,\ |m|\le j).
\end{equation}
The union of sets satisfying \eqref{eq:tests} for all $j$ is Bohr dense. Pad a fixed vector with zeros and let $j$ tend to infinity. This finite form of the rotation test occurs in \cite[Lemma 5.11]{BGM} and \cite[Lemmas 3.5 and 3.6]{GriB}.

\begin{prop}\label{prop:lift}
There is a compact metric system $(U,T)$ without fixed points, with metric $\rho$, having the following property. For every Bohr-dense $A\subset\Z$, $j,M_0\in\N$ and $\eta>0$ there are a finite $F_j\subset A\setminus[-M_0,M_0]$ satisfying \eqref{eq:tests} and a continuous $G_j:U\to U$ such that for all $x\in U$ and $f\in F_j$,
\begin{equation}\label{eq:g}
 \rho(G_jTx,TG_jx)<\eta,\qquad
 \rho(G_jT^{|f|}x,G_jx)<\eta .
\end{equation}
\end{prop}

\begin{proof}[Proof of \Thm{thm:main} assuming \Prop{prop:lift}]
Put $c=\min_x\rho(Tx,x)>0$. Take $\varepsilon_j>0$ with $\sum_j\varepsilon_j<c/2$ and $\sum_{j\ge i}\varepsilon_j\le2^{-i}$. Starting with $B_0=\id_U$, we will set $B_j=B_{j-1}G_j$. The order of composition matters. Each new map must preserve the estimates at the old times.

Suppose $B=B_{j-1}$ has been chosen. Let $M_0$ be the largest of $1$ and the absolute values of the times already chosen. Take $\eta$ so small that each $BT^k$, $0\le k\le M_0$, sends pairs at distance less than $\eta$ to pairs at distance less than $\varepsilon_j/M_0$. Use \Prop{prop:lift}. For $1\le t\le M_0$, consecutive terms of
\[
                      BT^kG_j T^{t-k}x,\qquad 0\le k\le t,
\]
are within $\varepsilon_j/M_0$ by the first part of \eqref{eq:g}. Thus the displacement $\rho(B_jT^tx,B_jx)$ differs from $\rho(BT^tG_jx,BG_jx)$ by less than $\varepsilon_j$. At the new times $t=|f|$ the second part of \eqref{eq:g} gives displacement less than $\varepsilon_j$ directly. Summing the errors gives
\[
 \rho(B_jTx,B_jx)\ge c/2,\qquad
 \rho(B_jT^fx,B_jx)\le2^{-i}\quad(f\in F_i,\ i\le j).
\]
The negative shifts follow by changing the starting point.

Fix $x\in U$ and take a pointwise subsequential limit of $n\mapsto B_jT^nx$ in $U^\Z$. The bounds hold at every coordinate, hence throughout its shift orbit closure. Take a minimal subsystem $(Y,S)$ there with metric $d_Y(y,z)=\sup_n2^{-|n|}\rho(y(n),z(n))$. The first bound excludes fixed points. The second gives $\Delta(f)\le2^{-i}$ for $f\in F_i$, hence uniform rigidity along $R=\bigcup_iF_i$. A cycle of length $b>1$ is impossible since every tail of $R$ meets $1+b\Z$.

Let $\mu$ be any ergodic invariant probability. For every $g\in L^2(\mu)$ we have $g\circ S^r\to g$ in $L^2$ along $R$, first for continuous functions and then by approximation. An eigenvalue $e(\xi)$ would satisfy $r\xi\to0$, forcing $\xi=0$ by Bohr density of the tails. By the spectral criterion $\mu$ is weakly mixing. Such a measure exists by compactness and ergodic decomposition. It has full support by minimality, so ergodicity of $\mu\times\mu$ implies transitivity of $S\times S$.
\end{proof}

\subsection{The geometric problem}
Let $G=E/\Lambda$ be a finite-dimensional real normed space modulo a full lattice, with the quotient metric $d_G$. A character $\chi:G\to\T$ lifts to a linear form $\ell_\chi$ integral on $\Lambda$. Its dual norm $\norm{\chi}_*=\norm{\ell_\chi}_{E^*}$ is its Lipschitz constant, as one sees by testing short segments.

\begin{theorem}\label{thm:flat}
For the system $(U,T)$ constructed in \Sec{sec:marker}, given $1<p<\sqrt2$, $K\ge1$ and $\varepsilon>0$, there are a lattice quotient $G$ of $\ell^p_N$, $a_*\in G$ and a continuous $V:G\to U$ with
\begin{align}
 V(g+a_*)&=TV(g),\label{eq:equiv}\\
 d_G(g,g')\le1&\ \Longrightarrow\ \rho(V(g),V(g'))<\varepsilon,\label{eq:flat}\\
 \norm{\chi}_*&\ge K\|\chi(a_*)\|_\T\qquad(\chi\in\widehat G).\label{eq:dual}
\end{align}
\end{theorem}

For each nonzero character, \eqref{eq:dual} says that its kernel comes within $1/K$ of $a_*$. Indeed, lift the shortest representative of $-\chi(a_*)$ by a vector of norm at most $1/K$. In \Sec{sec:lift} we solve several such equations simultaneously. This gives the times in \eqref{eq:tests}. Sections~\ref{sec:fourier}--\ref{sec:torus} prove the theorem.

\section{A fixed space for interpolation}\label{sec:marker}

We need one space $U$ in which to interpolate arbitrarily many points, in a way that commutes with the action. We first construct $U$ and then obtain the interpolation maps by applying its defining property to joins.

An $m$-marker for $(W,V)$ is an open set $O$ whose translates cover $W$ and for which $\cl O\cap V^i\cl O=\varnothing$ for $1\le i\le m$. The \emph{marker property} requires such sets for all $m\ge1$. It suffices to separate the open sets. Indeed, shrink a finite subcover by translates to compact sets, translate them back into $O$, and take a neighborhood of their union with closure in $O$.

The same shrinking gives a continuous $a:W\to[0,1]$ supported in $O$ such that every orbit visits $\{a=1\}$ in each block of some length $L$. We will use only $a\ge0$ and
\begin{equation}\label{eq:mass}
 \sum_{i=1}^L a(V^{-i}x)\ge1\qquad(x\in W).
\end{equation}
Put
\begin{equation}\label{eq:rok}
 h(x)=\sum_{j=1}^L\left(1-\sum_{i=1}^j a(V^{-i}x)\right)_+,
 \qquad t_+=\max(t,0).
\end{equation}
If $a(x)=0$, then $h(Vx)=h(x)+1$. The first term at $Vx$ is one, the others shift by one place and the last term at $x$ vanishes. This is a version of the topological Rokhlin lemma \cite[Lemma 3.3]{Lin}, \cite[Lemma 5.1]{TTY}. We adapt the circle shift construction of \cite[Lemma 5.3]{TTY} so that the target itself has the marker property.

\begin{lemma}\label{lem:universal}
There is a compact metric system $(U,T)$ with the marker property admitting a continuous equivariant map from every compact metric system with that property.
\end{lemma}
\begin{proof}
Fix $\alpha=(\sqrt5-1)/2$. For each $m$, let $U_m$ consist of the sequences $u\in\T^\Z$ for which the indices $i$ with $u(i+1)\ne u(i)+\alpha$ are pairwise more than $N_m$ apart. This shift space is closed, since two nearby exceptions persist under small perturbations.

Choose an open arc $I$ whose closure and its first $m$ translates by $\alpha$ are pairwise disjoint. Every orbit of this rotation visits $I$ within some fixed $L_m$ steps. Take $N_m>L_m+m+1$. The conditions
\[
 u(0)\in I,\qquad \|u(i+1)-u(i)-\alpha\|_\T<b\quad(0\le i<m)
\]
define an $m$-marker if $mb$ is less than the minimum distance between the closed arcs. Indeed the accumulated error over $m$ steps is at most $mb$, and every sequence has $L_m+m$ consecutive steps without exceptions.

Take $U=\prod_{m\ge1}U_m$ with any compatible metric $\rho$ and the left shift $T$ in every row. Pulling back the markers just constructed gives the marker property, so in particular there are no periodic points. The rows without exceptions give the map
\begin{equation}\label{eq:iota}
 \iota(t)_m(i)=t+i\alpha,\qquad T\iota(t)=\iota(t+\alpha).
\end{equation}
Given $(W,V)$ as in the statement, take $h_m$ from \eqref{eq:rok} for an $N_m$-marker. The desired map has entries $\alpha h_m(V^ix)\bmod1$, since exceptions occur only at visits to that marker.
\end{proof}

We keep this system $(U,T)$, the metric $\rho$, the number $\alpha$ and the integers $N_m$ throughout.

\begin{lemma}\label{lem:cover}
The marker property passes to finite unions of closed invariant subsystems.
\end{lemma}
\begin{proof}
Suppose $W=W_1\cup W_2$. By shrinking and then taking a small ambient neighborhood, a marker in either piece extends to an open set of $W$ with the same separation whose translates cover that piece.

Take such a $2m$-marker $M_2$ for $W_2$. Every orbit there visits it in each block of some length $L$. Take a $(2L+2m)$-marker $M_1$ for $W_1$ in the same way. Set
\[
 O=M_1\cup\Big(M_2\setminus\bigcup_{|i|\le m}V^i\cl{M_1}\Big).
\]
This open set misses its first $m$ translates and meets every orbit in $W_1$. In $W_2$ take two visits to $M_2$ in a block of length $2L$. They are more than $2m$ apart. Enlarging the block by $m$ at each end leaves room for at most one visit to $\cl{M_1}$, excluding at most one of the two visits. Shrink $O$ as above.
\end{proof}

In the join $U^{*r}$ a point consists of $x_i\in U$ with weights $b_i\ge0$ summing to one. Entries of weight zero are ignored. The action applies $T$ to the entries and fixes the weights.

\begin{lemma}\label{lem:join}
There are continuous equivariant maps $J_r:U^{*r}\to U$ and continuous maps $\lambda:[0,1]\times U^2\to U$, $A:U\to U$ with
\begin{align}
 \lambda(t,Tx,Ty)&=T\lambda(t,x,y),\label{eq:lambda1}\\
 \lambda(0,x,y)&=A(x),\qquad \lambda(1,x,y)=A(y).\label{eq:lambda2}
\end{align}
\end{lemma}
\begin{proof}
On $\{b_i\ge1/r\}$ pull back markers by projection to $x_i$. These closed invariant sets cover the join, so \Lem{lem:cover} and \Lem{lem:universal} give $J_r$. Write $J(t,x,y)$ for $J_2$ at weights $1-t,t$. To get the same map $A(x)=J(0,x,x)$ at both ends, put
\[
 \lambda(t,x,y)=
 \begin{cases}
 J(2t,x,y),&t\le1/2,\\
 J(2-2t,y,y),&t\ge1/2.
 \end{cases}
\]
The expressions agree at $1/2$ since the first entry then has weight zero.
\end{proof}

For a sequence $y$ in $U$ put $[y](i+s)=\lambda(s,y_i,y_{i+1})$ for $i\in\Z$, $0\le s\le1$. This is continuous by \eqref{eq:lambda2}. For fixed $a\in\Z$, as $t'-t\to0$ we have
\begin{equation}\label{eq:stability}
 \rho([y'](t'),T^a[y](t))\to0
\end{equation}
uniformly if $\rho(y'_i,T^ay_i)\to0$ uniformly at indices of positive weight in both expressions. Indeed, translate indices so $0\le t<1$ and pass to convergent subsequences. At an integral limit only one entry matters. The same compactness argument applies to $J_r$ and $\lambda$ with nearby weights.

\section{Choosing the times}\label{sec:lift}

First we turn approximate relations on a single sequence into uniform relations on $U$. The precision required of the sequence must be fixed before we know the times.

\begin{lemma}\label{lem:realize}
For every $\eta>0$ there is a $\kappa>0$ with the following property. Let $I\subset\Z$ be finite and $b:I\to\{0,1\}$. If $w:\Z\to U$ satisfies
\begin{equation}\label{eq:word}
 \rho(w(i+d),T^{b(d)}w(i))<\kappa\qquad(i\in\Z,\ d\in I),
\end{equation}
then some continuous $G_0:U\to U$ satisfies
\[
 \rho(G_0(T^dx),T^{b(d)}G_0(x))<\eta\qquad(x\in U,\ d\in I).
\]
\end{lemma}
\begin{proof}
We seek a map of the form
\[
 G_0(x)=\lambda(r(x),[w](t_0(x)),[w](t_1(x))).
\] By \eqref{eq:stability} and compactness, we may fix $\kappa,\delta>0$ so that it suffices to have
\[
 |r(T^dx)-r(x)|<\delta,\qquad t_j(T^dx)=t_j(x)+d
\]
for each $j$ of positive weight at $x$. Indeed the integer shift $d$ leaves the fractional part unchanged, so \eqref{eq:word} compares corresponding entries of the two interpolations. Only entries of positive weight on both sides matter, and $b(d)$ has just two possible values.

Take $M\in\N$ with $|d|<M\min(\delta,1)$ for all $d\in I$. For a $10M$-marker $O$ choose $a,h$ as in \eqref{eq:rok} and continuous $c:U\to[0,1]$ supported in $O$ and equal to one on $\supp a$. Put
\[
 t_0(x)=h(x),\quad t_1(x)=h(T^{4M}x)-4M,\quad
 r(x)=\max_{i\in\Z}\min(1,(2-|i|/M)_+)\,c(T^ix).
\]
The maximum uses only $|i|<2M$ and changes by at most $|d|/M$. If $r(x)<1$, then $a(T^ix)=0$ for $|i|\le M$, giving the identity for $t_0$. If $r(x)>0$, a visit to $O$ at some $|i|<2M$ excludes visits at $3M\le i\le5M$, giving the identity for $t_1$.
\end{proof}

\subsection{Simultaneous approximation}
If a finite set $F$ tests returns to zero for all frequency vectors $\beta$, its even dilate $2F$ does as well, by testing $F$ at $2\beta$. But when $\beta=1/2$ and $m=1$, approximating $m\beta$ to within $1/2$ requires an odd time. We must also choose the times inside $A$. The key is to control a lattice whose rank depends only on the number of frequencies tested.

\begin{lemma}\label{lem:basis}
Put $C_0=0$ and $C_r=1+4C_{r-1}$. A lattice of rank $r$ in any finite-dimensional normed space has a basis $b_1,\ldots,b_r$ over $\Z$ satisfying
\begin{equation}\label{eq:basis}
 \sum_i |t_i|\norm{b_i}\le C_r\norm{\sum_i t_i b_i}\qquad(t_i\in\R).
\end{equation}
\end{lemma}
\begin{proof}
The case $r=0$ is empty. For $r>0$ choose a shortest nonzero lattice vector $b_1$. It is primitive, hence extends to a basis by the Euclidean algorithm. Thus the image of the lattice under the quotient $\pi$ by $\R b_1$ is a lattice of rank $r-1$. Apply induction with the quotient norm and lift the resulting basis to $b_2,\ldots,b_r$. Rounding the optimal real adjustment along $b_1$ to the nearest integer gives lifts with
\[
 \norm{b_i}\le\norm{\pi b_i}+\tfrac12\norm{b_1}
              \le\norm{\pi b_i}+\tfrac12\norm{b_i}.
\]
Together with $b_1$ these form a basis. For $z=\sum_i t_i b_i$ we get $\sum_{i>1}|t_i|\norm{b_i}\le2C_{r-1}\norm z$. Add $|t_1|\norm{b_1}\le\norm z+\sum_{i>1}|t_i|\norm{b_i}$ to conclude.
\end{proof}

\begin{lemma}\label{lem:simultaneous}
Suppose $G=E/\Lambda$ and $a_*$ satisfy \eqref{eq:dual} with $K\ge4jC_j$. Let $\xi$ generate a dense subgroup of $G$ with $d_G(\xi,a_*)<1/K$. For any Bohr-dense $A\subset\Z$ and $M_0\ge1$, the set
\[
 \{f\in A: |f|>M_0,\ d_G(f\xi,0)<1\}
\]
contains a finite subset satisfying \eqref{eq:tests}.
\end{lemma}
\begin{proof}
Fix $\beta\in\T^j$ and an integer $m$ with $|m|\le j$. We seek a point $([v],m\beta)$ in $L=\cl{\Z(\xi,\beta)}$ with $v\in E$ and $\norm v\le1/2$. A character $(\chi,u)\in\widehat G\times\Z^j$ vanishes on $L$ precisely when
\begin{equation}\label{eq:relation}
 \chi(\xi)+u\cdot\beta=0 .
\end{equation}
Each $u$ determines at most one such $\chi$ by density. Hence the forms $\ell_\chi$ occurring here constitute a subgroup of the dual lattice of rank $r\le j$, being the image of a subgroup of $\Z^j$.

Use \Lem{lem:basis} in the dual norm to choose a basis $\ell_{\chi_i}$ of this subgroup. The shortest real representatives $s_i$ of $m\chi_i(\xi)$ satisfy
\[
 |s_i|\le j\big(\|\chi_i(a_*)\|_\T+\norm{\chi_i}_*d_G(\xi,a_*)\big)
       \le (2j/K)\norm{\chi_i}_*.
\]
By \eqref{eq:basis}, the linear functional sending $\ell_{\chi_i}$ to $s_i$ on their real span has norm at most $2jC_r/K\le1/2$. Extend it to $E^*$ by Hahn--Banach. The extension is evaluation at some $v\in E$ with $\norm v\le1/2$. Integer linearity gives $\chi([v])=m\chi(\xi)$ for every relation \eqref{eq:relation}. Thus every character vanishing on $L$ vanishes at $([v],m\beta)$, proving membership in $L$ by character separation on the quotient.

Deleting finitely many points preserves Bohr density. Since $G$ is a torus, the multiples of $(\xi,\beta)$ indexed by $f\in A$ with $|f|>M_0$ are dense in $L$. Approximating our point gives
\[
 d_G(f\xi,0)<1,\qquad \|(f-m)\beta\|_\infty<1/j .
\]
The inequalities persist in a neighborhood of $\beta$. Take a finite subcover of $\T^j$ for each $m$ and unite the selections.
\end{proof}

\begin{proof}[Proof of \Prop{prop:lift} assuming \Thm{thm:flat}]
Take $U$ from \Lem{lem:universal} and $\kappa$ from \Lem{lem:realize}. Use \Thm{thm:flat} with $\varepsilon=\kappa$ and $K=4jC_j$. Dense generators exist arbitrarily close to $a_*$, since the kernels of nonzero characters form a countable family of closed sets with empty interior. Choose such a $\xi$ within $1/K$ of $a_*$ and take $F_j$ from \Lem{lem:simultaneous}.

Put $w(i)=V(i\xi)$. By \eqref{eq:equiv} and \eqref{eq:flat},
\[
 \rho(w(i+1),Tw(i))=\rho(V(i\xi+\xi),V(i\xi+a_*))<\kappa .
\]
Also $d_G(|f|\xi,0)=d_G(f\xi,0)<1$ for $f\in F_j$, giving $\rho(w(i+|f|),w(i))<\kappa$. Apply \Lem{lem:realize} with $b(1)=1$ and $b(|f|)=0$. This is well defined since $|f|>1$.
\end{proof}

\section{Two Fourier estimates}\label{sec:fourier}

We associate a trigonometric polynomial $F_z$ to an array of phases $z$. When $\norm{F_z}_2$ is large we will use the polynomial to obtain a point of $U$. When it is small we will use a real function that increases by nearly one under a translation of $z$.

\subsection{Sampling a polynomial}
For integers $P\ge2$ put $A=A_P=P\lceil\log(P+1)\rceil$. On the space $\mathcal P_P$ of polynomials $f(t)=\sum_{r=0}^{P-1}c_re(rt)$ with the $L^2(\T)$ norm, consider the isometry
\[
 (\mathcal R_P f)(t)=e(\alpha)f(t+1/A).
\]
Write $\mathcal R=\mathcal R_P$ and $z_i(f)=(\mathcal R^if)(0)=e(i\alpha)f(i/A)$. As $A\ge P$, orthogonality modulo $A$ gives, on every interval $I$ of $A$ consecutive integers,
\begin{equation}\label{eq:sample}
 \frac1A\sum_{i\in I}|z_i(f)|^2=\norm f_2^2,\qquad
 \frac1A\sum_{i\in I}|z_{i+k}(f)-e(k\alpha)z_i(f)|^2
 \le (2\pi |k|P/A)^2\norm f_2^2.
\end{equation}
For the second bound apply the first to $f(\cdot+k/A)-f$, whose coefficients are $c_r(e(rk/A)-1)$.

\begin{lemma}\label{lem:peaks}
Fix an integer $M\ge1$ and put
\[
 b_i(f)=\left(\Re z_i(f)-\max_{1\le |k|\le M}\Re z_{i+k}(f)\right)_+ .
\]
Positive values occur more than $M$ steps apart. For all sufficiently large $P$ and every interval $J$ of $2A$ consecutive integers,
\begin{equation}\label{eq:lower}
 \frac1A\sum_{i\in J}b_i(f)^2\ge c_M\norm f_2^2,\qquad
 \frac1A\sum_{i\in J}|b_i(f)-b_i(g)|^2\le C_M\norm{f-g}_2^2
\end{equation}
for some $c_M,C_M>0$.
\end{lemma}

\begin{proof}
Nearby strict maxima would exceed one another. Also
$|b_i(f)-b_i(g)|\le2\max_{|k|\le M}|z_{i+k}(f-g)|$.
Bound the squared maximum by a sum and apply \eqref{eq:sample} to both halves of $J$ translated by $k$. This gives the second inequality.

For an exact rotation, the real part at $1$ strictly exceeds the real parts at $e(k\alpha)$ for $1\le|k|\le M$. The gap stays above some $c>0$ on a small arc about $1$. By compactness and irrationality, every point of the unit circle enters this arc in fewer than $C$ forward steps. For $z_i(f)\ne0$ choose $0\le j<C$ so that $e(j\alpha)z_i(f)/|z_i(f)|$ lies in the arc. Comparing each sample with the corresponding rotation gives the bound
\[
 c|z_i(f)|\le\max_{0\le j<C} b_{i+j}(f)
       +2\max_{|k|\le C+M}|z_{i+k}(f)-e(k\alpha)z_i(f)|.
\]
This also holds when $z_i(f)=0$. Take the root mean square over the first half of $J$. For $A\ge C$, each $i+j$ lies in $J$ and occurs at most $C$ times. By \eqref{eq:sample},
\[
 c\norm f_2\le \left(\frac C A\sum_{i\in J}b_i(f)^2\right)^{1/2}
                   +O_M(P/A)\norm f_2.
\]
Since $P/A\to0$, this proves the first inequality.
\end{proof}

\begin{lemma}\label{lem:code}
There is a continuous map $\Phi_P:\mathcal P_P\setminus\{0\}\to U$ with
$\Phi_P(\mathcal R_P f)=T\Phi_P(f)$. For fixed $m$ and $b>0$ and all sufficiently large $P$, every coordinate in row $m$ is $C_{m,b}A_P$-Lipschitz on $\norm f_2\ge b$.
\end{lemma}

\begin{proof}
Work first on the unit sphere. For row $m$ put $M=N_m$. When \Lem{lem:peaks} applies, take $a(f)=b_0(f)^2/(c_M A)$. Since $b_0(\mathcal R^if)=b_i(f)$, \eqref{eq:lower} gives \eqref{eq:mass} with $L=2A$. Form $h$ by \eqref{eq:rok} for $\mathcal R$ and put
\[
 (\Phi_P(f))_m(i)=\alpha h(\mathcal R^if)\pmod1.
\]
The increment is $\alpha$ except possibly where $b_i(f)>0$, so the row belongs to $U_m$.

By Cauchy--Schwarz and the second bound in \eqref{eq:lower}, applied also with one polynomial zero,
\[
 \frac1A\sum_{i=1}^{2A}|b_{-i}(f)^2-b_{-i}(g)^2|
 \le 2C_M\norm{f-g}_2 .
\]
Thus each of the $2A$ summands of $h$ is $2C_M/c_M$-Lipschitz. The same estimate holds after composition with any power of $\mathcal R$.

For smaller $P$ we still need a continuous equivariant map. The invariant closed sets $|c_r|\ge P^{-1/2}$ cover the unit sphere by Parseval. On each, $c_r/|c_r|$ intertwines $\mathcal R$ with rotation by $\alpha+r/A$. Pull back short arcs as markers, apply \Lem{lem:cover} and \Lem{lem:universal}, and keep row $m$. Assemble the rows and precompose with $f\mapsto f/\norm f_2$, which is $2/b$-Lipschitz on $\norm f_2\ge b$.
\end{proof}

\subsection{A first moment on a finite cycle}
Fix $1<p<\sqrt2$, put $p'=p/(p-1)$ and take
\begin{equation}\label{eq:scale}
 q=\lceil P^{1+2/p}\rceil,\qquad \kappa=2/p^2-1>0.
\end{equation}
On arrays $z\in\T^{Pq}$ indexed by $0\le r<P$, $0\le l<q$, use the commuting translations
\begin{equation}\label{eq:DR}
 (Dz)_{rl}=z_{rl}+l/q,\qquad (Rz)_{rl}=z_{rl}+\alpha+r/A_P .
\end{equation}
Define
\[
 F_z(t)=\frac1{\sqrt{Pq}}\sum_{r,l}e(z_{rl}+rt),\qquad
 E(z)=\norm{F_z}_2^2,\qquad H(z)=-\frac1q\sum_{d=0}^{q-1}d\,E(D^dz).
\]
By \eqref{eq:DR}, $F_{Rz}=\mathcal R_P F_z$, so $E$ and $H$ are $R$-invariant. By Parseval,
\[
 E(D^dz)=\frac1{Pq}\sum_r\left|\sum_l e(z_{rl}+dl/q)\right|^2.
\]
Under $D$ each energy moves back one place in the sum defining $H$. Only $E(z)$ moves from the first place to the last. This accounts for the term $-E(z)$ below.

\begin{lemma}\label{lem:energy}
We have
\begin{equation}\label{eq:drift}
 H(Dz)-H(z)=1-E(z).
\end{equation}
For every $\xi\in\R^{Pq}$,
\begin{align}
 \norm{F_{z+\xi}-F_z}_2&\le\frac{2\pi q^{1/p'}}{\sqrt{Pq}}\norm{\xi}_p,\label{eq:fieldest}\\
 |H(z+\xi)-H(z)|&\le\frac{C(1+\log q)}P\norm{\xi}_1.\label{eq:heightest}
\end{align}
\end{lemma}

\begin{proof}
For each row, discrete Parseval gives $\sum_{d=0}^{q-1}|\sum_l e(z_{rl}+dl/q)|^2=q^2$. Summing over the $P$ rows and dividing by $Pq$ yields $\sum_{d=0}^{q-1}E(D^dz)=q$. Since $D^qz=z$, reindexing gives
\[
 q\big(H(Dz)-H(z)\big)=\sum_{d=1}^{q-1}E(D^dz)-(q-1)E(z)=q-qE(z).
\]

Write $\xi_r$ for row $r$. Using $|e(t)-1|\le2\pi|t|$, Parseval in $t$, H\"older's inequality and $p<2$, we get
\[
 \frac{\sqrt{Pq}}{2\pi}\norm{F_{z+\xi}-F_z}_2
 \le\left(\sum_r\norm{\xi_r}_1^2\right)^{1/2}
 \le q^{1/p'}\left(\sum_r\norm{\xi_r}_p^2\right)^{1/2}
 \le q^{1/p'}\norm{\xi}_p.
\]
For the last bound expand the squares in $E(D^dz)$. The coefficient of $e(z_{rl}-z_{rl'})$ in $H$, for $l\ne l'$, has modulus
\[
 \frac{1}{Pq^2}\left|\sum_{d=0}^{q-1}d\,e((l-l')d/q)\right|
 =\frac{1}{Pq|1-e((l-l')/q)|}
\]
by differentiation of the geometric sum. A fixed entry occurs in both orders of each pair. Since $|1-e(t)|\ge4\|t\|_\T$, each partial derivative is bounded by
\[
 \frac{4\pi}{Pq}\sum_{j=1}^{q-1}\frac1{|1-e(j/q)|}
 \le\frac{2\pi}{P}\sum_{j=1}^{\lfloor q/2\rfloor}\frac1j
 \le\frac{C(1+\log q)}P.
\]
Integrate along the segment from $z$ to $z+\xi$.
\end{proof}

To see the choice of $q$, allow a factor $A_P$ in \eqref{eq:fieldest} for \Lem{lem:code}. With logarithms omitted, the two bounds on $\norm{\xi}_p\le K$ then have orders $P^{1/2}q^{1/p'-1/2}$ and $P^{-1}(Pq)^{1/p'}$. They agree when $q=P^{1+2/p}$.

For $\norm{\xi}_p\le K$, substitute \eqref{eq:scale} into \eqref{eq:fieldest} and use $\norm{\xi}_1\le K(Pq)^{1/p'}$ in \eqref{eq:heightest}. This gives
\begin{align}
 \norm{F_{z+\xi}-F_z}_2&=O_K(P^{-1-\kappa}),\label{eq:Fest}\\
 |H(z+\xi)-H(z)|&=O_K(P^{-\kappa}\log P).\label{eq:Hest}
\end{align}
By \Lem{lem:code}, if both polynomial norms are at least $b>0$, each fixed coordinate in row $m$ changes by $O_{m,b,K}(P^{-\kappa}\log P)$. Compactness and the product topology then give
\begin{equation}\label{eq:codeest}
 \rho(\Phi_P(F_{z+\xi}),\Phi_P(F_z))=o(1).
\end{equation}
All these estimates are uniform in the indicated arrays and translations as $P\to\infty$.

\section{Interpolation on a suspension}\label{sec:suspension}

By \eqref{eq:drift}, $H$ increases by nearly one where $\norm{F_z}_2$ is small. Where this norm is large we can use $\Phi_P$. To pass continuously between successive arrays, form the torus
\[
 M=M_{P,q}=(\R\times\T^{Pq})/\big((s+1,z)\sim(s,Dz)\big).
\]
Its lattice is generated by $(1,-\omega)$ and $\{0\}\times\Z^{Pq}$, where $\omega_{rl}=l/q$. For $x=[s,z]$ let $\phi$ be the horizontal flow and let $\xi\in\R^{Pq}$ act by vertical translation. In coordinates,
\[
 \phi_u x=[s+u,z],\qquad x+\xi=[s,z+\xi],\qquad Rx=[s,Rz].
\]
Fix $K\ge1$ and use \eqref{eq:scale}. Interpolate $H$ linearly by setting
\[
 h([s,z])=(1-s)H(z)+sH(Dz)\qquad (0\le s\le1).
\]
For $0<\theta<1$ and an integer $L\ge9$ put
\begin{equation}\label{eq:conf}
 c([s,z])=\max_{d\in\Z}\left(1-\frac{|d-s|}{L}\right)_+
              \min\left(1,\frac{\norm{F_{D^dz}}_2}{\theta}\right).
\end{equation}
Both functions are continuous and $R$-invariant. Changing representatives reindexes the maximum, which is locally finite.

Consider
\begin{equation}\label{eq:xy}
 x'=\phi_u x+\xi,\qquad |u|\le1,\qquad \norm{\xi}_p\le K .
\end{equation}
Uniformly in these choices as $P\to\infty$,
\begin{align}
 |c(x')-c(x)|&\le |u|/L+o(1),\label{eq:cvar}\\
 |h(x')-h(x)-u|&\le\theta^2|u|+o(1)\qquad\text{if }c(x)<2/3.\label{eq:hvar}
\end{align}
Indeed, in \eqref{eq:conf} the first factor changes by at most $|u|/L$ and the second by $o(1)$ using \eqref{eq:Fest}. Each interval $[d,d+1]$ crossed from $s$ to $s+u$ has $|d-s|\le2$. Its first factor exceeds $2/3$, so $c(x)<2/3$ implies $E(D^dz)<\theta^2$. By \eqref{eq:drift}, the slope of $h$ there is $1-E(D^dz)$. Integrate on each piece and apply \eqref{eq:Hest} to the vertical change.

\begin{lemma}\label{lem:coarse}
For $B\ge1$ there is a continuous $U$-valued map $J(x,v)$ on $c(x)>1/4$, $|v|\le B$, with $J(Rx,v)=TJ(x,v)$. For each $\varepsilon>0$ there exists $\delta>0$ depending only on $\varepsilon$ such that, for pairs in the domain satisfying \eqref{eq:xy},
\[
 |u+v'-v|<\delta\quad\Longrightarrow\quad
 \rho(J(x',v'),J(x,v))<\varepsilon
\]
for all sufficiently large $P$. The threshold for $P$ may depend on $B,L,\theta,K$.
\end{lemma}

\begin{proof}
Set $N=L+\lceil B\rceil+3$. On $\max_{|d|\le N}\norm{F_{D^dz}}_2>\theta/4$ put
\[
 w_d=(\norm{F_{D^dz}}_2-\theta/8)_+,\qquad
 C(z)=J_{2N+1}\left(\left(\frac{w_d}{\sum_{|b|\le N}w_b},
                         \Phi_P(F_{D^dz})\right)_{|d|\le N}\right).
\]
The denominator exceeds $\theta/8$. We evaluate $\Phi_P$ only at positive weights, where the input norm is greater than $\theta/8$. By \Lem{lem:code}, $C(Rz)=TC(z)$. With $N$ fixed, \eqref{eq:Fest} controls the normalized weights and \eqref{eq:codeest} controls entries of positive weight at both arguments. Hence compactness of the join gives $\rho(C(z+\xi),C(z))=o(1)$ whenever both values exist and $\norm{\xi}_p\le K$.

For $i=\lfloor s+v\rfloor$ define
\[
 J([s,z],v)=\lambda(s+v-i,C(D^iz),C(D^{i+1}z)).
\]
Some $d$ with $|d-s|\le L$ has $\norm{F_{D^dz}}_2>\theta/4$. Both $i$ and $i+1$ are within $N$ of $d$, so both values exist. Changing representatives shifts the indices, and \eqref{eq:lambda2} gives continuity at integers. Equivariance follows from that of $C$. Represent $x'$ by $(s+u,z+\xi)$. In comparing the interpolations at $s+v$ and $s+u+v'$, common entries differ by $o(1)$. Thus \eqref{eq:stability} gives $\delta$ from $\lambda$ alone, before we choose $P$.
\end{proof}

On $c>1/4$ set $D_0(x)=J(x,0)$. In the overlap $1/4<c<2/3$ we need better accuracy without reducing the allowed step $u$. Since $h$ increases by nearly $u$, subtract $h$ from the interpolation parameter. To keep $|v|\le B$, interpolate between the two bounding multiples of $B$. With $a=B\lfloor h(x)/B\rfloor$, put
\[
 Q(x)=\lambda\left(\frac{h(x)-a}{B},J(x,a-h(x)),J(x,a+B-h(x))\right).
\]
Again \eqref{eq:lambda2} gives continuity, and $Q(Rx)=TQ(x)$.

\begin{lemma}\label{lem:fine}
Given $\eta>0$, take $\theta$ sufficiently small and $B$ sufficiently large. For every fixed $L\ge9$ and all sufficiently large $P$, we have $\rho(Q(x'),Q(x))<\eta$ for pairs in the overlap satisfying \eqref{eq:xy}.
\end{lemma}
\begin{proof}
By \eqref{eq:hvar} the outer parameters $h/B$ differ by at most $(1+\theta^2+o(1))/B$. For each $a'\in B\Z$ used in both interpolations, put $v=a'-h(x)$ and $v'=a'-h(x')$. Then $|u+v'-v|\le\theta^2+o(1)$. Choose tolerances for the outer interpolation by \eqref{eq:stability}, then apply \Lem{lem:coarse}, whose $\delta$ is independent of $B$ and $\theta$.
\end{proof}

\section{Proof of the geometric theorem}\label{sec:torus}

The character bound will require many copies of $M$. We can make $Q$ as accurate as needed after choosing the number of copies. For $D_0$ we must set the accuracy first. We arrange that only one value of $D_0$ is ever needed and interpolate it last.

\begin{proof}[Proof of \Thm{thm:flat}]
Take
\[
 G=\T\times M^n,\qquad g=(\tau,x_1,\ldots,x_n),\qquad
 a_*=(\alpha,[0,\beta],\ldots,[0,\beta]),\quad \beta_{rl}=\alpha+r/A_P.
\]
For $0<\delta<1$ and $\gamma>0$, define the norm on the covering space by
\begin{equation}\label{eq:norm}
 \norm{(t,u,\xi)}^p
 =\frac{\sum_j|u_j|^p}{\delta^p}
  +\frac{\sum_j\norm{\xi_j}_p^p}{K^p}
  +\frac{|t+\alpha\sum_j u_j|^p}{\gamma^p}.
\end{equation}
This is the $\ell^p$ norm after an invertible linear change of variables. Thus $G$ is a full lattice quotient of $\ell^p_N$ with $N=1+n(1+Pq)$. If $d_G(g,g')\le1$, a minimizing lift gives
\begin{equation}\label{eq:move}
 \begin{gathered}
 x'_j=\phi_{u_j}x_j+\xi_j,\qquad
 \tau'=\tau-\alpha\sum_j u_j+v\pmod1,\\
 |u_j|\le\delta,\qquad \norm{\xi_j}_p\le K,\qquad |v|\le\gamma.
 \end{gathered}
\end{equation}

A character with a nonzero vertical coefficient has $\norm{\chi}_*\ge K$ by \eqref{eq:norm}, since that coefficient is integral. Otherwise its lift is $bt+\sum_j k_j u_j$ with $b,k_j\in\Z$. Indeed, the lattice vector $(1,-\omega)$ in the $j$th copy of $M$ forces $k_j$ to be integral. Taking $t=-\alpha\sum_j u_j$ and $\xi=0$ gives
\[
 \norm{\chi}_*\ge\delta\left(\sum_j|k_j-b\alpha|^{p'}\right)^{1/p'}
 \ge\delta n^{1/p'}\|b\alpha\|_{\T}
 =\delta n^{1/p'}\|\chi(a_*)\|_{\T}.
\]
Thus \eqref{eq:dual} holds once $\delta n^{1/p'}\ge K$.

\smallskip
\noindent\textit{The weights.}
Write $c_j=c(x_j)$ and $h_j=h(x_j)$. Let $\varphi,\psi:[0,1]\to[0,1]$ increase linearly from zero to one on $[1/4,1/2]$ and $[1/2,2/3]$, respectively, and be constant on either side. Put
\[
 p_0=\prod_{i=1}^n(1-\varphi(c_i)),\qquad
 p_j=\varphi(c_j)\prod_{i<j}(1-\varphi(c_i))\qquad (1\le j\le n).
\]
To see that the weights sum to one, put $s_0=1$ and $s_j=\prod_{i=1}^j(1-\varphi(c_i))$. Then $p_j=s_{j-1}-s_j$ for $j\ge1$ and $p_0=s_n$. Split each $p_j$ with $j\ge1$ by setting
\[
 b_0=p_0,\qquad b_j=p_j(1-\psi(c_j)),\qquad d_j=p_j\psi(c_j),\qquad d=\sum_{j=1}^n d_j .
\]
If $b_0>0$, all $c_j<1/2$. If $b_j>0$ for $j\ge1$, then $1/4<c_j<2/3$. Finally, $d_i>0$ forces $c_i>1/2$, hence $\varphi(c_i)=1$ and $p_j=0$ for $j>i$. Thus at most one $d_i$ is positive.

For positive $b_j$ use the corresponding entries
\[
 Z_0=\iota\left(\tau+\alpha\sum_j h_j\right),\qquad Z_j=Q(x_j)\quad(1\le j\le n).
\]
When $d>0$ let $i$ be the unique index with $d_i>0$. Set
\begin{equation}\label{eq:V}
 V(g)=\lambda\left(d,\
 J_{n+1}\left(\left(\frac{b_j}{1-d},Z_j\right)_{j=0}^n\right),\
 D_0(x_i)\right).
\end{equation}
Since $\sum_{j=0}^n b_j=1-d$, the inner weights sum to one for $d<1$. At $d=0$ omit $D_0(x_i)$ and at $d=1$ omit the join, as in \eqref{eq:lambda2}. Positive weights use only entries in their domains, and $i$ is locally constant where $d>0$. Compactness of $U$ and independence of zero-weight entries give continuity at all boundaries. Adding $a_*$ preserves $c_j,h_j$ and acts by $T$ on each entry, by \eqref{eq:iota} and equivariance of $Q,D_0$. This gives \eqref{eq:equiv}.

\smallskip
\noindent\textit{The order of choices.}
For the last interpolation in \eqref{eq:V}, choose $0<\eta<1/4$ so the output of $\lambda$ changes by less than $\varepsilon$ if $|d'-d|<\eta$ and each entry of weight at least $\eta$ on both sides changes by less than $\eta$. Otherwise take convergent subsequences as $\eta\to0$. At the limit all positive-weight entries agree, a contradiction.

Use \Lem{lem:coarse} at $v=v'=0$ with accuracy $\eta$ and take $\delta$ strictly below its bound. Now fix $n$ with $\delta n^{1/p'}\ge K$. By \eqref{eq:move} and \eqref{eq:cvar}, all weights can be made arbitrarily close by increasing $L$ and then $P$. If $d,d'\ge\eta$, taking $|d_j-d'_j|<\eta$ forces the same index $i$ on both sides. The choice of $\delta$ then controls $D_0(x_i)$.

If $1-d,1-d'\ge\eta$, the normalized weights can also be made arbitrarily close. By compactness of the join we need only control entries of positive weight on both sides to an accuracy depending on $n,\eta$. For $j\ge1$ both $x_j,x_j^\prime$ then lie in the overlap, so we may use \Lem{lem:fine}. If $b_0,b'_0>0$, the horizontal terms in \eqref{eq:move} cancel those from \eqref{eq:hvar}, giving
\[
 \left\|\tau'+\alpha\sum_j h'_j-\tau-\alpha\sum_j h_j\right\|_{\T}
 \le\gamma+|\alpha|n(\theta^2+o(1)).
\]
Uniform continuity of $\iota$ controls $Z_0$. Thus after $\delta,n$ choose $\gamma,\theta$ small and $B$ large, then $L$ large, and finally $P$ large. This gives $\rho(V(g'),V(g))<\varepsilon$ uniformly for $d_G(g,g')\le1$, as required in \eqref{eq:flat}.
\end{proof}

\begin{proof}[Conclusion of the proof of \Thm{thm:main}]
Since $K$ is arbitrary, \Lem{lem:simultaneous} and \Lem{lem:realize} give \Prop{prop:lift} in every test dimension. The precomposition argument in \Sec{sec:reduction} now gives $R\subset A$ and $(Y,S)$ as required.
\end{proof}

\section{Four colors}\label{sec:color}

For a set $D$ of integers, a proper coloring for $D$ assigns different colors to $i$ and $i+s$ for all $i$ and all $s\in D$. We can ask for such a coloring on $\Z$ or on $\Z/P\Z$. A three-coloring on $\Z$ implies that some $\xi\in\T$ satisfies $\|s\xi\|_\T\ge1/3$ for every $s\in D$ \cite[Corollary 2]{Astra}, \cite[Proposition 2]{K2}. Thus four is a lower bound whenever $D$ is Bohr recurrent.

\begin{lemma}\label{lem:openfour}
Let $(Y,S)$ be an infinite minimal system. There are a coloring $c:Y\to\{1,2,3,4\}$ and a number $\sigma>0$ such that
\[
               d_Y(z,Sy)<\sigma\quad\Longrightarrow\quad c(z)\ne c(y).
\]
\end{lemma}
\begin{proof}
As $S$ has no fixed points, some nonempty open $W$ satisfies $\cl W\cap S\cl W=\varnothing$. By minimality its translates cover $Y$, so it is a $1$-marker. Form $h$ from $W$ by \eqref{eq:rok} and put
\[
       u(y)=\alpha h(y)\bmod 1,\qquad \delta(y)=\|u(Sy)-u(y)\|_\T.
\]
For $y\notin W$ we have $h(Sy)=h(y)+1$, so $\delta(y)=\|\alpha\|_\T>1/3$. Choose $1/3<r_0<r_1<r_2<\|\alpha\|_\T$. Take three open arcs $I_i$ of length $r_0$ centered at $0,1/3,2/3$. The sets
\[
 O_i=\{y:u(y)\in I_i,\ \delta(y)>r_1\}\quad(1\le i\le3),
 \qquad O_4=\{y:\delta(y)<r_2\}
\]
cover $Y$, since $r_1<r_2$ and the arcs cover $\T$. If $y,Sy\in\cl{O_i}$ for $i\le3$, then $\delta(y)\ge r_1$ while $u(y),u(Sy)\in\cl{I_i}$ force $\delta(y)\le r_0$. Also $\cl{O_4}\subset\{\delta\le r_2\}\subset W$, so $\cl{O_4}$ misses its image. Thus each nonempty $\cl{O_i}$ has positive distance from $S\cl{O_i}$. Choose $\sigma$ smaller than all these distances and color each point by the first set containing it.
\end{proof}

\begin{corollary}\label{cor:griesmer}
Every Bohr-dense $A\subset\Z$ contains a Bohr-dense $D\subset A\setminus\{0\}$ admitting a proper four-coloring. Moreover, $D$ can be chosen so that each $(D-m)\setminus\{0\}$ admits a proper finite coloring.
\end{corollary}
\begin{proof}
Apply \Thm{thm:main} first to $A$, obtaining $R_0$ and $(Y_0,S_0)$, and then to $R_0-1$, obtaining $R$ and $(Y,S)$. Take $D=1+R'$ where $R'$ is a tail of $R$ with $\Delta(r)<\sigma/3$. For $s\in D$,
\begin{equation}\label{eq:close}
                 d_Y(S^sy,Sy)\le\Delta(s-1)<\sigma/3 .
\end{equation}
Thus $0\notin D$ and $i\mapsto c(S^iy)$ works for any $y$. Also $D\subset R_0$. For $m\ne0$, $S_0^{r-m}$ tends uniformly to $S_0^{-m}$ along $R_0$. The limit has no fixed point, nor does any nonzero power. Hence all the powers indexed by $(D-m)\setminus\{0\}$ move every point by at least some $\delta_m>0$, including the finitely many early terms. Color an orbit by a finite partition of diameter less than $\delta_m$.
\end{proof}

This answers Griesmer's question \cite[Problem 6.1]{GriK}. It also gives a short criterion for using an entire prescribed set, related to the realization problem of Donoso and Shao \cite[Problem 1.3]{DS}.

\begin{prop}\label{prop:criterion}
Let $R\subset\Z\setminus\{0\}$ be Bohr dense. Some infinite minimal system is uniformly rigid along $R$ if and only if there are positive weights $w(r)\to0$ as $|r|\to\infty$ in $R$ such that
\[
        1+U_w,\qquad U_w=\left\{\sum_{r\in R}n_rr:\ 
             n_r\in\Z,\quad\sum_{r\in R}|n_r|w(r)<1\right\},
\]
admits a proper finite coloring. The sums have finite support. Four colors then suffice.
\end{prop}
\begin{proof}
For necessity take $\sigma$ from \Lem{lem:openfour} and put $w(r)=\Delta(r)/\sigma$. These weights are positive since $S$ has no periodic points. Subadditivity gives $\Delta(u)<\sigma$ on $U_w$, so the preceding orbit coloring works on $1+U_w$.

Conversely let $q(t)$ be the infimum of $\sum |n_r|w(r)$ over representations of $t$, truncated at one, with value one if there is no representation. Combining sums gives subadditivity, so $q(s-t)$ is a translation-invariant pseudometric. For the nonempty color classes $C_i$ put $v_i(n)=\inf_{m\in C_i}q(n-m)$, as in the distance argument of Pestov \cite[Theorem 7.1]{Pes}. Then $|v_i(n+r)-v_i(n)|\le w(r)$. If $n\in C_i$, then $v_i(n)=0$ and $v_i(n+1)=1$, since $q(m-n-1)<1$ would give $m-n\in1+U_w$. Pass to a minimal subsystem of the shift orbit closure of $(v_i(n))_i$ as in \Sec{sec:reduction}.
\end{proof}

\subsection{One finite set for every sufficiently large period}
We now choose the differences before fixing the period. The same finite set must test all rotations of a given dimension and admit a proper coloring modulo every sufficiently large integer. Weak mixing supplies two orbit segments of consecutive lengths, which we can concatenate to obtain all these periods.

\begin{prop}\label{prop:periodic}
Let $A\subset\N$ be Bohr dense. Given integers $d\ge1$, $M\ge0$ and $\varepsilon>0$, there is a finite $D\subset A$ with
\[
 \min_{s\in D}\|(s-m)\beta\|_\infty<\varepsilon
          \qquad(\beta\in\T^d,\ m\in\Z,\ |m|\le M)
\]
admitting a proper four-coloring on $\Z/P\Z$ for every sufficiently large $P$. If $\varepsilon\le1/3$, three colors cannot suffice.
\end{prop}
\begin{proof}
Let $D_*$ be the Bohr-dense subset of $A$ in the proof of \Cor{cor:griesmer}, and retain $Y,S,c,\sigma$ from that construction. For each $|m|\le M$ the open sets
\[
               \{\beta\in\T^d:\|(s-m)\beta\|_\infty<\varepsilon\},\qquad s\in D_*,
\]
cover $\T^d$. Take a finite subcover for each $m$ and let $D$ be the union of their index sets. Every $s\in D$ satisfies \eqref{eq:close}.

Put $H=\max D$. By uniform continuity take $\delta>0$ so that $d_Y(u,v)<\delta$ implies $d_Y(S^ju,S^jv)<\sigma/(3H)$ for $0\le j<H$. If $d_Y(z_{i+1},Sz_i)<\delta$ for all $i$, then for $1\le s\le H$,
\[
 d_Y(z_{i+s},S^sz_i)
 \le\sum_{j=0}^{s-1}d_Y(S^jz_{i+s-j},S^{j+1}z_{i+s-j-1})
 <\frac{s\sigma}{3H}\le\frac{\sigma}{3}.
\]

Take a nonempty open $V$ of diameter less than $\delta$. By transitivity of $S\times S$, some positive iterate $a$ takes a point of $V\times V$ into $V\times S^{-1}V$. Thus there are $y_0,y_1\in V$ with $S^ay_0,S^{a+1}y_1\in V$. Write $P=ba+r$ with $0\le r<a$. For all sufficiently large $P$ we have $b\ge r$, so $P=(b-r)a+r(a+1)$. Concatenate $b-r$ copies of the first of the following segments and $r$ copies of the second,
\[
 (y_0,Sy_0,\ldots,S^{a-1}y_0),\qquad (y_1,Sy_1,\ldots,S^a y_1),
\]
then repeat the resulting block periodically to define $(z_i)_{i\in\Z}$. At each junction both $Sz_i$ and $z_{i+1}$ lie in $V$. The preceding estimate and \eqref{eq:close} give $d_Y(z_{i+s},Sz_i)<2\sigma/3$ for $s\in D$. Hence $i\mapsto c(z_i)$ works modulo $P$. A three-coloring would lift to $\Z$. The lower bound at the start of \Sec{sec:color} would give $\xi\in\T$ with $\|s\xi\|_\T\ge1/3$ for all $s\in D$. This contradicts the test at $m=0$ and $\beta=(\xi,0,\ldots,0)$ when $\varepsilon\le1/3$.
\end{proof}

\begingroup
\fontsize{9.8pt}{11.4pt}\selectfont
\clearpage
\pdfbookmark[1]{References}{refsection}
\renewcommand{\refname}{References}

\endgroup
\end{document}